\documentclass[10pt,a5paper,reqno]{amsart}
\usepackage[a5paper,inner=16mm,outer=16mm,top=17mm,bottom=18mm,headheight=12pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}

\numberwithin{equation}{section}

\newcommand{\ii}{\imath}
\newcommand{\UI}{\dot U^\ii}

\newcommand{\A}{\mathcal A}

\newcommand{\D}{\Delta}
\newcommand{\ff}{\mathbf f}
\newcommand{\jj}{\widetilde{\jmath}}
\newcommand{\one}{\mathbf1}

\newcommand{\p}{\mathfrak p}
\newcommand{\cat}{\mathcal C}
\newcommand{\g}{\mathfrak g}

\newcommand{\KK}{K_0^{\mathrm{split}}}
\newcommand{\h}{\tfrac12}
\newcommand{\va}{\varsigma}
\title[Type AIII and cyclotomic Brauer categories]{Cyclotomic Brauer categories and the $\imath$-canonical basis in quasi-split type AIII}
\date{26 December 2026 \quad Proposed proof, research draft}
\begin{document}
\begin{abstract}
We propose a comparison between indecomposable graded projectives
for cyclotomic Brauer categories and the $\imath$-canonical basis of
a highest weight module in type AIII over characteristic zero. The
argument uses auxiliary type D parabolic categories with a common
lower endpoint for all Levi intervals. Endomorphism fullness detects
individual summands after forgetting the grading. A comparison of
two triangular expansions then recovers the grading. We treat both
integral and half-integral spectra, including repeated roots, and
explain the parameter change at odd level. Simple classes are
interpreted by restricted duality.
\end{abstract}
\maketitle

\section{Introduction}

Gao and Rui \cite[p.~5]{GR} proposed that projective covers and
simples for the path algebra of a cyclotomic Brauer category should
realize the $\ii$-canonical and dual $\ii$-canonical bases. Their
question follows the ungraded categorification in \cite{GRS}.
The graded presentations of \cite{Half,Int,BSW} allow one to ask
for an equality over $\Z[q,q^{-1}]$. The existence of a grading
alone gives no equality of distinguished bases.

Let $I=\Z$ or $I=\h+\Z$, with edges between neighbors and
$\tau i=-i$. Work over $\C$. Fix a monic polynomial
\[
 f(z)=\prod_{i\in I}(z-i)^{m_i},\qquad
 a=\sum_i m_i>0,\qquad \Lambda=\sum_i m_i\varpi_i .
\]
Only finitely many $m_i$ are nonzero. We use the left-action
convention of \cite[\S10]{BSW} for the affine Brauer category.
We take its $f$-cyclotomic quotient with the admissible bubble
specialization, then split idempotents and add finite sums. We use
the graded lift $\cat_f$ from the homogeneous cyclotomic
$2$-representation in that reference. An object of $\cat_f$ is
equivalently a finitely generated graded projective via Yoneda,
using right modules over the category. The empty word is denoted
by $\one_f$.

Let $U$ be the quantum group of the line $I$. We use the coideal
generators and coproduct of \cite[(2.2),(3.7)]{BWW},
\[
 b_i=F_i+q^{\va_i}E_{-i}K_i^{-1},\qquad
 \Delta(F_i)=1\otimes F_i+F_i\otimes K_i^{-1}.
\]
The exponents are zero except as follows. In the integral case
$\va_0=-1$. In the half-integral case set $h=1/2$, and take
\begin{equation}\label{exponent}
 (\va_h,\va_{-h})=
 \begin{cases}(1,0)&a\text{ even},\\(0,1)&a\text{ odd}.\end{cases}
\end{equation}
The convention with fixed exponents and a shifted source weight
is explained in Section~\ref{sec:quot}. Write $\A=\Z[q,q^{-1}]$.
Use the bar-invariant $\ii$-basis with lower coefficients in
$q^{-1}\Z[q^{-1}]$ on highest weight modules.

\begin{theorem}\label{main}
For every $f$ as above there is an isomorphism of integral
$U^\ii$-modules, in the modified sense,
\[
 \KK(\cat_f)\ \longrightarrow\ L_\A(\Lambda),
 \qquad [\one_f]\longmapsto\eta_\Lambda ,
\]
where the target is restricted to the coideal. A shift upwards
acts by $q$. The generating functor of color $i$ acts by $b_i$.
One shift of each nonzero indecomposable gives exactly the
$\ii$-canonical basis. With the dual normalization the classes
of graded simples give the coordinate functionals dual to this
basis.
\end{theorem}

The dual here is the span of the coordinate functionals. No finite
length assumption on arbitrary projectives is intended.
The statement concerns the full category and is independent of
whether the empty label survives a particular endomorphism corner.

The proof uses a second, universal assertion. In the modified
algebra the basis of indecomposable $1$-morphisms is called
$\ii$-orthodox in \cite[Theorem 6.18]{BWW}. We compare this basis
to the $\ii$-canonical basis before taking a cyclotomic quotient.
We first detect the specialization at $q=1$ by inserting
arbitrarily large multiplicities at the vertices under study.
The comparison is then lifted without identifying any grading
on parabolic category $\mathcal O$ with a diagrammatic grading.

\section{Preliminaries on the two bases}\label{pre}

We work first on a finite symmetric interval $J$ of vertices. The
weight lattice has fundamental weights $\varpi_i$. Write
$\bar\lambda$ for the image of a weight in $X^\ii=X/(1+\tau)X$,
and $\kappa_i=\langle h_i-h_{-i},\lambda\rangle$ if
$\kappa=\bar\lambda$. At a fixed vertex also retain the parity of
$\langle h_0,\lambda\rangle$. These data determine $\kappa$.
Use the parameters from \cite[(3.7)--(3.13)]{BSW} restricted to $J$,
with the choice $\va_h=1$ on the half-integral line at this stage.
These are geometric parameters in the sense of
\cite[Theorem 5.10]{BWW}. The functions $c_i$ depend on just the
coordinate at $i$, so their restrictions give the same local
relations. A word is read with the first operation on the right.

Let $\ff$ be the negative half, written with generators $\theta_i$.
Write $c_b$ for its canonical basis, indexed by $b\in B(\infty)$.
Let $d(b)$ be the height of its positive root content. Give
$\UI1_\kappa$ the filtration by word length in the $b_i$.
The leading image of a word $b_{i_d}\cdots b_{i_1}1_\kappa$ is
$\theta_{i_d}\cdots\theta_{i_1}$. The associated graded statement
also follows from the triangular isomorphism below. For each $b$
let $C_b$ be the modified $\ii$-canonical element and $P_b$ the
$\ii$-orthodox element normalized by its top quiver Hecke
projective. Both have top $c_b$. We suppress the source $\kappa$.

Here and below we use the following established inputs.
\begin{enumerate}
\item The construction and triangularity of the modified basis
are those of \cite[Theorem 6.17 and Corollary 6.20]{BW}.
For a dominant lift $\lambda$ of $\kappa$, evaluation at
$\eta_\lambda$ is based by the stability theorem of
\cite[Remarks 3.4.2, 4.1.5, Theorems 4.1.1, 4.3.1 and Lemma 4.2.1]{W}.
Indeed the black set is empty, so the parameters required are
$q^{-1}$ on the fixed vertex, $1$ on a disconnected pair and
$1,q$ in either order on the adjacent pair. In the notation of
\cite[\S3.4]{W} one takes the first highest weight to be zero.
The cyclic coideal module is the full highest weight module:
a word in the $b_i$ has leading word in the $F_i$ on the highest
vector, with the other terms of lower height. Induction gives
cyclicity over $\Q(q)$.
\item The graded categorification, the classification of its
indecomposables and the standard flag formula are
\cite[Theorems 6.5, 6.18 and (6.39)]{BWW}. The top algebra is
the ordinary quiver Hecke algebra with the signed geometric
parameters there. Its characteristic-zero indecomposable
projectives realize the canonical basis
\cite[Remark 6.19]{BWW}. Scaling a crossing of unlike colors to
change the scalar in a geometric polynomial does not change
these classes: choose two scalars with product the required
ratio for each unordered pair. This intertwines the quadratic
and braid relations and fixes all word classes.
\end{enumerate}

We record more precisely the triangular facts that will be used.
Let $j$ be the isometry of \cite[Theorem 5.12]{BWW} and set
$\jj=\psi j\psi^\ii$, where $\psi,\psi^\ii$ are the two bars.
For a homogeneous $x1_\kappa=1_\nu x1_\kappa$ one has
\begin{equation}\label{j}
 \jj(b_ix1_\kappa)=\theta_i\jj(x1_\kappa)
      +q^{\nu_i-\va_i-1}\,{}_{-i}\widetilde R(\jj(x1_\kappa)).
\end{equation}
The second operator lowers height by one, and $\jj(1_\kappa)=1$.
This is \cite[(5.45)--(5.49)]{BWW}. In particular leading terms
and all lower terms of words supported on $J$ use only $J$.

\begin{lemma}\label{tri}
In the $q$-adic Laurent series field,
\begin{align*}
 \jj(P_b)&=c_b+\sum_{d(t)<d(b)} p_{tb}c_t,
         &p_{tb}&\in\N((q)),\\
 \jj(C_b)&=c_b+\sum_{d(t)<d(b)} a_{tb}c_t,
         &a_{tb}&\in q\Z[[q]] .
\end{align*}
Here $\N((q))$ means Laurent series bounded below with nonnegative
integer coefficients. The first assertion holds also for the
primed parameter family of \cite[\S3.3]{BWW}.
\end{lemma}
\begin{proof}
The first line is the standard flag formula under the commutative
diagram (6.47) of \cite{BWW}. A lower stratum removes a pair of
opposite colors. The primed crossing polynomials remain scalar
multiples of powers of $x-y$, so the same theorem applies.

For clarity we give the limit argument for the second line.
In any bounded range of heights choose dominant lifts $\lambda$
with all simple coordinates tending to infinity, preserving
$\bar\lambda=\kappa$. This is possible by adding multiples of
$\varpi_i+\varpi_{-i}$. For large lifts the ordinary basis
vectors $c_t^-\eta_\lambda$ in this range are independent and
give the canonical basis in the corresponding weight spaces.
Indeed the annihilator in the negative half is generated as a
left ideal by the simple divided powers of respective degrees
$\langle h_i,\lambda\rangle+1$.
By stability and the leading term of $C_b$, its value is the
$\ii$-canonical vector with leading term $c_b^-\eta_\lambda$.
All other terms have strictly smaller height and coefficients
in $q^{-1}\Z[q^{-1}]$. Equivalently one can use the large-weight
characterization in \cite[Theorem 6.17]{BW} by splitting the
large weight into two large dominant summands and using their
based Cartan inclusion.

Within this finite range the Gram matrices of the vectors
$c_t^-\eta_\lambda$ tend to the Gram matrix of the $c_t$ in
$\Q((q^{-1}))$, by \cite[(5.31)]{BWW}. This last matrix is
invertible, by weight orthogonality and nondegeneracy on each
weight. Taking pairings as in \cite[(5.34)]{BWW} and multiplying
by the inverse matrices shows that the coordinates themselves
converge to those of $j(C_b)$. The subspace
$q^{-1}\Z[[q^{-1}]]$ is closed for this convergence. Apply the
bar and use $\psi^\ii(C_b)=C_b$ to obtain the second line.
\end{proof}

\begin{lemma}[Integral form and uniqueness]\label{integral}
In a fixed column the $\A$-span of the $C_b$ is the
divided-power form of \cite[after (3.8)]{BWW}. Within this
form $C_b$ is the unique bar-fixed lift of $c_b$ with lower
$\jj$-coefficients in $q\Z[[q]]$ as in Lemma~\ref{tri}.
\end{lemma}
\begin{proof}
For an element in the divided-power form, expand over $\Q(q)$
in the $C_t$. Choose a dominant lift so large that all the
finitely many terms in this expansion survive. The divided
powers belong to the completion of the ordinary integral
modified algebra by \cite[after (3.8)]{BWW}, so evaluation
on the highest vector lies in the module lattice. The evaluated
$C_t$ are distinct members of an $\A$-basis by stability.
Hence every coefficient is in $\A$.

Conversely, express $c_b$ in the ordinary negative half as
an $\A$-linear combination of homogeneous divided-power words
of height $d(b)$. Lift each factor to the corresponding
divided power in the column with the required intermediate
idempotents. Formula (3.8) of \cite{BWW} shows that even at
a fixed vertex its leading term is the ordinary divided power.
The sum therefore differs from $C_b$ by a combination of
$C_t$ of smaller height. Its coefficients are integral by the
first inclusion. Induction starting with the empty word proves
the reverse inclusion.

For uniqueness expand the difference of two lifts in this
basis. At maximal remaining height each nonzero coefficient
is also its $\jj$-coefficient by Lemma~\ref{tri}. It is
bar-fixed in $\A$ and belongs to $q\Z[[q]]$, which forces it
to vanish. Here integrality is essential. Over $\Q(q)$ the
nonzero scalar $q/(1+q^2)$ would satisfy both the bar and
series conditions.
\end{proof}

\begin{lemma}[Recovering the grading]\label{rig}
Suppose $P_b(1)=C_b(1)$ for every label in a column, where
specialization is in the free integral form. Then $P_b=C_b$ for
all labels in that column.
\end{lemma}
\begin{proof}
Write $P_b-C_b=\sum_t f_t C_t$. By Lemma~\ref{integral} the
$f_t$ are integral Laurent polynomials with $f_t(1)=0$.
If the sum is nonempty, take a
nonzero coefficient of maximal height. In the $\jj$-image its
coefficient at $c_t$ is precisely $f_t$. Lemma~\ref{tri} says
that every coefficient of $f_t$ in degrees $\le0$ is nonnegative.

For the other degrees use the contravariant equivalence
\cite[(3.51)]{BWW}. It fixes words and reverses shifts when one
takes the graded opposite, so it induces $\psi^\ii$. It carries
an indecomposable to an indecomposable for the primed parameters.
The top of $\psi^\ii(P_b)$ is $c_b$. Indeed the top projection
sends each word to the same quiver Hecke word in both parameter
families. These words span over $\Q(q)$, so the induced map is
the ordinary bar fixing the $\theta_i$, and it fixes every
canonical element. Consequently there is no residual shift and the primed
indecomposable has label $b$. Applying the first argument to the
barred difference shows that $f_t(q^{-1})$ has nonnegative
coefficients in degrees $\le0$ too. Now $f_t(1)=0$ forces $f_t=0$,
a contradiction. This argument does not assume the two diagram
presentations are literally identical.
\end{proof}

\section{Parabolic tiltings and wedges}\label{wedge}

Write $N$ for a positive integer or a positive half-integer
and take
\[
 J= \{-N+1,-N+2,\ldots,N-1\},\quad
 A_N=\{-N+\h,-N+\tfrac32,\ldots,N-\h\}.
\]
We always take $N$ large enough that the indicated diagrams have
the required vertices. Let $u_1,\ldots,u_k$ belong to $J$ and put
\[
 d_s=N+u_s,\quad p_s=d_1+\cdots+d_s,\quad p_0=0,\quad n=p_k .
\]
Assume $n\ge4$. Let $\g=\mathfrak{so}_{2n}$ with positive roots
$\varepsilon_i\pm\varepsilon_j$ for $i<j$ and $\rho_j=n-j$.
Use the standard parabolic $\p$ with Levi
$\bigoplus_s\mathfrak{gl}_{d_s}$ and Levi Weyl group $W_L$.
Let $w_L$ be its longest element. We denote full and parabolic
Verma modules by $M$ and $\D$, and the corresponding tiltings
by $T$ and $T^\p$.

Use $x(\xi)=\xi+\rho$ as coordinates. For a Levi-dominant label
these coordinates are strictly decreasing in each block. When all
entries lie in $A_N$, associate to $[\D(\xi)]$ the monomial
\begin{equation}\label{char}
 [x^{(k)}]\,\otimes\cdots\otimes[x^{(1)}]\quad\text{in}\quad
 W_N=\bigwedge^{d_k} V_N\otimes\cdots\otimes\bigwedge^{d_1}V_N ,
\end{equation}
where $V_N$ is the natural $U_q(\mathfrak{sl}_{2N})$-module and
each bracket is the normalized subset vector, with the entries
listed in increasing order. We use \eqref{char} on flags at
$q=1$ and call the resulting additive character $\chi$. The
basis of $W_N$ used at generic $q$ is the tensor product
$\ii$-canonical basis. The tilting character comparison needed
below is ungraded.

\begin{proposition}\label{tilt}
If $x(\xi)$ has entries in $A_N$, then
$\chi(T^\p(\xi))$ is a single $\ii$-canonical basis vector of
$W_N$ evaluated at $q=1$. Its leading subset word is
\eqref{char}. The assertion allows singular infinitesimal characters.
\end{proposition}
\begin{proof}
All standard labels involved are in the dot orbit of $\xi$, hence
stay in the alphabet. We explain the parabolic projection and the
change of conventions.

First use Bao's convention \cite{Bao}, with variable $v$ and
letter word
\[
 g(\gamma)=(-x_n(\gamma),\ldots,-x_1(\gamma)).
\]
This transformation takes the simple roots in our convention to
those with the fork on the left and takes $\rho$ to
$(0,-1,\ldots,1-n)$. We need the all-even case of
\cite[Theorem 4.15(1)]{Bao} with sequence $0^n$. We detail the
indices, in particular on singular orbits. Place a word in the orbit of a
D-antidominant word $g_0$, with
$|g_0(1)|\le g_0(2)\le\cdots\le g_0(n)$. Its stabilizer is generated
by the simple reflections fixing $g_0$. Equation (3.7) of \cite{Bao}
identifies that orbit module with the Hecke permutation module
induced from the trivial representation of this stabilizer.
An ascent acts by the reflection, a descent adds the correction
$v^{-1}-v$, and a stabilizing reflection acts by $v^{-1}$.
For the fork the comparison is between $-g(1)$ and $g(2)$.

Write $W$ for the Weyl group, $H$ for the stabilizer, and
$w_0,w_H$ for their longest elements. Let $a,b$ be minimal
representatives in $H\backslash W$ with $g(\nu)=g_0a$ and
$g(\gamma)=g_0b$. Use the ordinary Hecke basis $H_w$ and its
Kazhdan--Lusztig basis $\underline H_w$, normalized by
$\underline H_s=H_s+v$. The spherical module embeds by
\[
 M_{g_0a}\longmapsto\underline H_{w_H}H_a
   =\sum_{u\in H}v^{\ell(w_H)-\ell(u)}H_{ua}.
\]
Indeed the displayed sum for $a=1$ is a right $v^{-1}$-eigenvector
for all generating reflections of $H$, by pairing $u$ with $us$.
Its bar has the same property and the same leading coefficient,
so is equal to it. The eigenvector is unique with that support
and normalization by the same pairwise equations. This proves
the formula for $\underline H_{w_H}$ by triangularity.
Length additivity gives the other sums, whose supports are
disjoint. The embedding respects bars by
\cite[Theorem 3.10 and Corollary 3.11]{Bao}, since $M_{g_0}$
is fixed. Consequently $T_{g_0b}$ maps to
$\underline H_{w_H b}$ by bar invariance and congruence to
$H_{w_H b}$ modulo $v\Z[v]$ in the standard basis. Reading off
$H_{w_Ha}$ shows that the coefficient at $M_{g_0a}$ specializes
to $P_{w_Ha,w_Hb}(1)$. This calculation only involves the
given orbit and is unchanged by enlarging $A_N$.

For comparison use the shifted labels of
\cite[(3.7) and Lemma 3.18(1)]{Hu} in the transformed root
coordinates. Put $d=-g_0$ and $\lambda=w_0d$. These are
dominant and antidominant, respectively. Both are integral
weights for type D since all pairwise sums and differences of
entries are integral on either alphabet. The labels for
$-\nu-2\rho$ and $-\gamma-2\rho$ have shifted coordinates
$a^{-1}d$ and $b^{-1}d$, as the words carry a right action.
Thus they are $x\lambda$ and $y\lambda$ for
\[
 x=a^{-1}w_Hw_0,\qquad y=b^{-1}w_Hw_0.
\]
These are minimal modulo the right stabilizer $w_0Hw_0$,
since $a^{-1}w_H$ and $b^{-1}w_H$ are longest in their right
cosets and right multiplication by $w_0$ complements lengths.
Ordinary tilting reciprocity and the singular character formula
therefore give
\begin{align*}
 (T(\gamma):M(\nu))
   &=[M(-\nu-2\rho):L(-\gamma-2\rho)]\\
   &=P_{xw_0,yw_0}(1)=P_{w_Ha,w_Hb}(1).
\end{align*}
This identifies the full tilting character with $T_{g(\gamma)}$
at $v=1$, including when some entries are zero.

In each reversed Levi block project to the quantum exterior power.
The kernel is generated by images of $H_j+v$ at internal adjacent
positions. In fact the Hecke rule above kills repeated adjacent
letters in the quotient and sends a decreasing pair to $-v$ times
its increasing rearrangement. Sorting gives a basis indexed by
strictly increasing words: the map assigning zero to repeats and
$(-v)^{\mathrm{inv}}$ times the sorted word otherwise kills every
such image and is inverse on sorted words. The kernel is stable
under the $\ii$-bar because $H_j+v$ is bar invariant. It is stable
under the ordinary tensor bar as well, by the ordinary Hecke bar
compatibility, or by removing the invertible quasi-$K$-matrix
from the $\ii$-bar. It is a $U$-submodule by type A Schur--Weyl
duality. The induced ordinary bar on each wedge is the normalized
one. In Bao's convention the nonconstant terms of the ordinary
quasi-$R$-matrix lie in $U^+_\beta\otimes U^-_{-\beta}$ for
$\beta>0$. For a last letter $a$, a negative-half monomial
acting nontrivially on it must contain $F_{a+1/2}$. A positive
monomial of the matching degree contains $E_{a+1/2}$, which
requires the letter $a+1$. The preceding letters are smaller
than $a$ and positive operators can only decrease them. Thus
the nonconstant terms vanish. Induction on the word length shows
that the increasing highest vector is bar fixed. The wedge is
minuscule, generated from it by the elementary moves
with coefficient one. The quotient for a product of blocks
intertwines tensor bars by naturality of the quasi-$R$-matrix,
and intertwines the coideal bars by the quasi-$K$-matrix.

If $g$ is strictly increasing inside every block, the image of
$T_g$ is bar invariant and congruent to the indicated tensor
monomial modulo $v$ over $\Z[v]$. Sorting introduces no negative
powers. To see uniqueness, the tensor canonical basis, and then
the $\ii$-canonical basis, are unitriangular over $\Z[v]$ with
identity constant term in this convention. A bar-fixed difference
in $v$ times the monomial lattice would have coefficients both
in $v\Z[v]$ and invariant under $v\mapsto v^{-1}$ in the last
basis. They all vanish. Thus the projection is one basis vector.

We now check that it is the parabolic tilting character. Put
$D_L\gamma=-w_L(\gamma+\rho)-\rho$ and
$w\cdot\gamma=w(\gamma+\rho)-\rho$. By parabolic tilting
reciprocity \cite[Theorems 6.6--6.7]{So} and the alternating
formula \cite[Corollary 3.6]{Hu} at $v=1$,
\begin{align}
 (T^\p(\xi):\D(\nu))
 &= [\D(D_L\nu):L(D_L\xi)]\notag\\
 &=\sum_{w\in W_L}(-1)^{\ell(w)}
       [M(w\cdot D_L\nu):L(D_L\xi)]\notag\\
 &=\sum_{z\in W_L}(-1)^{\ell(zw_L)}
       (T(w_L\cdot\xi):M(z\cdot\nu)).\label{alt}
\end{align}
For the first equality, the parabolic tilting equivalence in
\cite[Proposition 3.7]{Liu} interchanges projectives and tiltings
and transforms standard labels by $D_L$, since
$w_L\cdot(-2\rho-\gamma)=D_L\gamma$. Apply parabolic BGG
reciprocity \cite[Theorem 3.4]{Liu} to the projective of
label $D_L\xi$ with the dominant orbit bound. Equivalently,
in the costandard formulation of \cite[Theorem 6.7]{So},
contragredient duality fixes simples and takes standards to
costandards, so their composition multiplicities agree. The finite
type orbits have dominant and antidominant representatives,
including on walls, as required for that equivalence.
For the last equality put $z=ww_L$. Then
$w\cdot D_L\nu=-(z\cdot\nu)-2\rho$ and
$D_L\xi=-(w_L\cdot\xi)-2\rho$, so ordinary tilting reciprocity
applies.
The word $g(w_L\cdot\xi)$ is increasing in every block.
The sorting sign of $g(z\cdot\nu)$ at $v=1$ is
$(-1)^{\ell(zw_L)}$ since the inversion number in the reversed
blocks is $\ell(w_L)-\ell(z)$. Levi-singular words project to zero.
Thus \eqref{alt} is precisely the projection just computed.

Finally change to the highest weight convention by
\[
 v\longmapsto q^{-1},\quad E_i\longmapsto F_{-i},\quad
 F_i\longmapsto E_{-i},\quad K_i\longmapsto K_{-i}.
\]
This semilinear isomorphism intertwines the coproducts by
\cite[(1.2)]{Bao} and \cite[(2.2)]{BWW}. By
\cite[Propositions 2.3 and 2.8]{Bao} it sends the paired
generators $e_i,f_i$ for $i>0$ to $b_{-i},b_i$, respectively.
In the adjacent case the image of $f_h$ is
$K_h^{-1}E_{-h}+F_h=F_h+qE_{-h}K_h^{-1}$,
giving $\va_h=1$. The fixed generator goes to
$F_0+q^{-1}E_0K_0^{-1}$.
On a single normalized wedge use
$[a_1<\cdots<a_d]\mapsto[-a_d<\cdots<-a_1]$.
This formula intertwines the minuscule actions and ordinary bars
with no scalar. On tensor products the ordinary tensor bars
correspond by the normalized quasi-$R$ intertwining equation
\cite[(2.6)]{BW}. The two halves of the quantum group are
interchanged, while the tensor factors keep their order.
Likewise the coideal intertwiner of
\cite[Proposition 2.11]{Bao} is transported from the negative
to the positive half. Its defining equation becomes
\cite[(4.9)]{BW} with constant term one, so uniqueness in
\cite[Theorem 4.8]{BW} identifies it. Hence the transported
bar-fixed bases agree by triangular uniqueness, with $v\Z[v]$
changed to $q^{-1}\Z[q^{-1}]$. This gives exactly \eqref{char}.
\end{proof}

\begin{remark}
For a reproducible check of the indexing, the accompanying
\texttt{check-d4.py} builds the spherical basis by multiplying
by $H_s+v$ and removing lower constant terms. Independently it
computes ordinary Kazhdan--Lusztig polynomials by the descent
recursion and finds the minimal indices from the antidominant
basepoint. The two computations agree on $334\,977$ coefficients
across $40$ type $\mathrm D_4$ orbits representing all $16$
standard stabilizers. At $v=1$ sorting also agrees with
\eqref{alt} for all eight consecutive block decompositions
on these orbits. No finite test is used in the proof.
\end{remark}

\section{An auxiliary spectral realization}\label{aux}

Fix a finite symmetric interval $S\subset I$ and an integer $r>0$.
Take $u_s$ in $S$ and choose $N$ of the same lattice type, so
large that $S\subset J$, $N>\max_s|u_s|+2r+2$ and $n\ge4$.
The multiplicities of the $u_s$ will be chosen later.
Put
\[
 \Lambda'=\sum_{s=1}^k\varpi_{u_s},\qquad
 c_s=u_s+p_{s-1}-n+\h,\qquad
 (\lambda_c)_j=c_s\quad(p_{s-1}<j\le p_s).
\]
The shifted blocks of $\lambda_c$ are the intervals
\[
 (u_s-\h,u_s-\tfrac32,\ldots,-N+\h).
\]
Let $M_0=\D(\lambda_c)$ and $M_d=M_0\otimes V^{\otimes d}$ with
$V$ the natural representation of $\g$. In this section the
auxiliary polynomial is
\begin{equation}\label{auxpol}
 F(z)=(z-N)^k\prod_{s=1}^k(z-u_s).
\end{equation}
Its level is $2k$ even when the level in Theorem~\ref{main} is odd.
We use the entire algebra of this auxiliary polynomial. No
separation between its $k$ equal auxiliary roots is needed.

\begin{lemma}\label{full}
$M_0$ is simple tilting. For $0\le d\le r$, the endomorphism algebra
of the $d$-strand object of the $F$-cyclotomic category maps
isomorphically to $\End_{\g}(M_d)$, with the dot on the new strand
given by one half the difference of total and old Casimirs.
In particular each spectral word summand has its full endomorphism
algebra in this realization.
\end{lemma}
\begin{proof}
For a positive non-Levi difference with positive integral pairing,
the larger entry in the earlier block is interchanged with a
smaller entry in a later block. The smaller entry already occurs
in the earlier block since the lower endpoints coincide. The
reflected coordinates are Levi-singular. For a sum root with
entries $x,y$ and $x+y>0$, the replacements are $-y<x$ and
$-x<y$. They are in the same respective intervals as the original
entries since the alphabet is symmetric and both intervals begin
at its minimum. In different blocks this gives a repetition.
In the same block the two removed entries are distinct. At least
one inserted entry duplicates a retained entry: if both inserted
values lay in $\{x,y\}$, their sum would be unchanged, contrary
to $x+y>0$. Thus every term in the parabolic Jantzen sum is
singular. The sum formula \cite{Hu} gives simplicity, and duality
gives tilting.

The type $D$ first parabolic in \cite[Theorem 5.4]{RS} now applies,
as all $d_s\ge 2r$. Its parameters in (4.9) are $u_s$ followed in
reverse order by $d_s-u_s=N$. Its dot from (3.14) is
$\Omega+\tfrac12 C_V$, or $\tfrac12(C_{\rm total}-C_{\rm old})$.
The endomorphism identification is the action map in that theorem.
We reflect the order of tensor factors to read new strands on
the left, as in \cite[Remark 10.3]{BSW}. The change of dot in
\cite[Remark 2.2]{BSW} and the signed vertical reflection
immediately following that remark each supply a minus sign.
Their composite preserves the dot. Taking the corner for any
simultaneous generalized-eigenspace idempotent preserves the
isomorphism. All $M_d$ are tilting, by the tensor identity and
duality, and so are their summands.
\end{proof}

\begin{lemma}\label{word}
On a word with colors in $S$ of length at most $r$, the character
of its spectral object in $M_d$ is
\[
 (b_{i_d}\cdots b_{i_1})_{q=1}\,\eta_{\Lambda'}
 \quad\text{inside } W_N|_{q=1}.
\]
Here the highest weight vector is the tensor of the highest
subset vectors, and $L(\Lambda')$ is the Cartan component.
\end{lemma}
\begin{proof}
In \eqref{char} the initial intervals are filled from the
minimum of the alphabet, hence are the highest subsets of the
wedges. The block of length $N+u_s$ has highest weight
$\varpi_{u_s}$. On a standard with shifted coordinates $x$ the
tensor identity and the minuscule type A rule give a standard
factor for each legal change $x_j\mapsto x_j\pm1$ within a
Levi block, with a repetition forbidden. More explicitly,
the Levi filtration of $V$ has one natural and one dual natural
quotient per block. Tensoring by the inducing simple and applying
Levi tensor product decomposition gives precisely these changes.
The Casimir difference on such a factor is
$\pm x_j+\tfrac12$. On a filtered input the old Casimir preserves
the filtration and acts on each standard by its scalar. The
total Casimir preserves submodules. Thus taking the generalized
$i$-eigenspace selects precisely moves of the two forms
\[
 i-\h\longrightarrow i+\h,\qquad
 -i+\h\longrightarrow -i-\h .
\]
Generalized-eigenspace projection is exact here, since a product
of the corresponding linear factors annihilates the filtered
module. Both moves stay in the alphabet. In particular the move
down from the minimum would have color $N$ and has been excluded.
At $q=1$ the two moves act as $F_i+E_{-i}$ with coefficient one
in each wedge, and the coproduct sums them over the blocks.
Induction proves the assertion.
\end{proof}

\begin{lemma}\label{cartan}
The Cartan inclusion $L(\Lambda')\hookrightarrow W_N$ takes the
$\ii$-canonical basis onto a subset of the $\ii$-canonical basis
of $W_N$. At $q=1$ the intersection of that latter basis with
the specialized Cartan subspace is precisely this subset.
\end{lemma}
\begin{proof}
The ordinary highest weight Cartan inclusion is based
\cite[Corollary 2.7]{BW}. Iterate the two-factor assertion using
compatibility with tensor products of based inclusions. It
intertwines the ordinary bar, and hence the coideal bar since
the quasi-$K$-matrix acts naturally. Triangular uniqueness
identifies the two $\ii$-bases on the image. Both bases are
integral bases, so the included subset spans a free direct
summand and specialization preserves the assertion.
\end{proof}

\section{Detecting indecomposables}\label{detect}

We detail two technical points about forgetting the grading and
restricting a column. These points allow us to use fullness in
Lemma~\ref{full} without assuming a comparison of gradings.

\begin{lemma}\label{local}
Let a graded functor be full on the graded endomorphisms of an
indecomposable $P$ whose degree-zero endomorphism ring is local.
Suppose the image has finite-dimensional total endomorphism
algebra over $\C$. After forgetting the grading the image is zero
or indecomposable.
\end{lemma}
\begin{proof}
For a nonzero image the degree-zero part of its endomorphism
algebra $D$ is a quotient of a local ring, hence local.
The radical of $D$ is homogeneous: it is invariant under the
action of $\C^\times$ by the grading. The semisimple quotient
$D'$ inherits that action, with $(D')_0$ still local. The
connected torus fixes the central primitive idempotents, so
there is just one matrix factor. An algebraic one-parameter
subgroup of $\operatorname{PGL}_m$ is conjugate into its diagonal
torus. Its fixed matrices contain all diagonal idempotents,
forcing $m=1$. Thus $D$ is local.
\end{proof}

\begin{lemma}\label{restrict}
Use a finite symmetric interval $S$ with its restricted geometric
parameters, and a cyclotomic quotient of \cite[Definition 10.5]{BSW}
over $\C$ with homogeneous local polynomials $z^{m_i}$ on the
ambient set of colors. Take the source weight $\kappa$ on $S$ to
be the restriction of the ambient source. The functor from
the principal column on $S$ to the cyclotomic category on words
in $S$ is graded full, also for shifted summands.
\end{lemma}
\begin{proof}
A diagram with all colors in $S$ is evaluated with the indicated
ambient source. The local weights $\nu_i$, fixed parity and
$\gamma_i$ of \cite[(3.15)]{BSW} at each step are unchanged.
The same is true of the other local parameters. To check the
weight indices, if the targets of two words agree upon restriction,
write the difference of root contents as $\alpha$.
Then $(1-\tau)\alpha$ restricts to zero. The finite type A Cartan
matrix on $S$ is invertible, hence the coefficients of $\alpha$
are symmetric. The image of $\alpha$ in the ambient $X^\ii$
vanishes: paired simple roots sum to zero there, and
$\alpha_0=2\varpi_0-\varpi_1-\varpi_{-1}$ also has zero image
when present. This verifies composition. Equivalently one can
work directly with diagrams between words at the specified source.

The reduced diagram spanning theorem
\cite[Lemma 5.9]{BWW}, used in \cite[Lemma 10.6]{BSW}, puts
every closed component in the rightmost region, leaving strings
with boundary and dots. The labels along any remaining string
are determined up to sign by its boundary, so lie in $S$.
The rightmost bubble algebra acts by scalars under the cyclotomic
relations, including for colors outside $S$. Thus every morphism
lifts, degree by degree. Multiplying lifts on both sides by
the chosen idempotents proves fullness on summands.
\end{proof}

\begin{theorem}\label{univ}
With the restricted parameters of \cite{BSW} the $\ii$-orthodox
and modified $\ii$-canonical bases coincide on each finite
symmetric interval, in every source column.
\end{theorem}
\begin{proof}
Fix $S$, a source $\kappa$, a label $b$, and $r\ge\max(1,d(b))$.
Choose a dominant lift $\Lambda'$ of $\kappa$ on $S$ with each
coordinate at least $r+1$. Such lifts exist by the paired additions
in the proof of Lemma~\ref{tri}. List the indices with their
multiplicities as $u_1,\ldots,u_k$. Enlarge to the alphabet of
Section~\ref{aux}. Observe that the source of the auxiliary
cyclotomic representation for $F$ restricts to $\kappa$:
its level is even, and its weight is the image of
$\Lambda'+k\varpi_N$ by \cite[(10.3)]{BSW}. The vertex $N$ lies
outside $J$.

For clarity, consider the linear map on the split Grothendieck
group of the principal column, specialized at $1$, obtained by
sending objects to their ungraded spectral summands and applying
$\chi$. On words of length at most $r$ the construction is as
follows. First use Lemma~\ref{restrict}, then forget shifts and
use \cite[Theorem 10.8]{BSW} for $F$. This equivalence identifies
color summands with the generalized eigenspaces of the dot since
on the color $i$ summand the dot is $i$ plus a nilpotent
\cite[(9.13) and proof of Theorem 10.8]{BSW}.
Evaluate the Brauer action on $M_0$ as in Lemma~\ref{full}.
The defining polynomial and bubble relations on $M_0$ are those
of \eqref{auxpol}, by \cite[Lemmas 4.11, 4.14 and Theorem 4.15]{RS}.
This is an additive functor, so respects all split relations.
It exists on longer words too. If necessary take its character in
the free space on all parabolic standards and then project to
the alphabet. Lemma~\ref{word} says that on our bounded words
the result is exactly evaluation at the highest vector for
$\Lambda'$ at $q=1$.

The same conclusion holds for $P_b$. Indeed by
\cite[Theorem 6.8]{BWW} the representing object is a shifted
summand of a divided-power word of height $d(b)$ and its class
is a linear combination of divided-power words of heights at
most $d(b)$ in this interval. Divided-power words are summands
of ordinary words. At $q=1$ the ordinary divided powers are
obtained by dividing by factorials, and the fixed-node
$\ii$-divided powers are polynomials in $b_0$ of the indicated
degree divided by factorials, by \cite[(3.8)]{BWW}. Thus the
bounded word comparison extends by linearity over $\Q$.
Alternatively use the leading word filtration and recursively
eliminate the top homogeneous part at each length.

By Lemmas~\ref{restrict} and \ref{local} the image of the
representing indecomposable is zero or indecomposable after
forgetting shifts. Its endomorphism algebra is preserved in
$\mathcal O^\p$ by Lemma~\ref{full} applied to the ordinary
word of which it is a summand. Thus if nonzero it gives one
indecomposable tilting. Its labels remain in the alphabet by
Lemma~\ref{word} and additivity of standard multiplicities.
By Proposition~\ref{tilt} its character is a single specialized
$\ii$-basis vector in $W_N$.

The result is nonzero. In fact the height-$d(b)$ term of
$P_b(1)\eta_{\Lambda'}$ is $c_b^-\eta_{\Lambda'}$ at $1$,
which survives by the lower bound on the coordinates of
$\Lambda'$ on $S$. To see this explicitly, replace each $b_i$
in a word by its negative and positive parts. A positive part
reduces the final height by two relative to the all-negative
term. Thus the leading action is the ordinary negative-half
action, including after specialization. The ordinary canonical
vectors of heights at most $r$ supported on $S$ stay independent
by the highest weight presentation, or by their being distinct
members of the integral canonical basis after evaluation.

We have proved that $P_b(1)\eta_{\Lambda'}$ is a single
specialized $\ii$-basis vector in the Cartan component by
Lemma~\ref{cartan}. The $S$-highest weight submodule generated by
the highest vector is based for the ordinary basis and for the
$\ii$-basis. For the latter assertion, the components of the
positive quasi-$K$-matrix involving an outside simple root
annihilate this submodule, by the ordinary weight support.
The remaining intertwiner is the one for $S$ by its normalized
defining equations. Thus we may identify the label inside $S$.
The height-$d(b)$ term identifies it uniquely as the vector
with label $b$. Stability gives that same vector for
$C_b(1)\eta_{\Lambda'}$.

Finally evaluation on this bounded part of the specialized
column is injective: the leading images of its basis elements
are the independent ordinary canonical vectors just described.
Hence $P_b(1)=C_b(1)$. This holds for every $b$, since the
auxiliary data may depend on the height. Lemma~\ref{rig} proves
the assertion over $\A$.
\end{proof}

\section{Passage to the prescribed level}\label{sec:quot}

We now use the original polynomial $f$, without auxiliary roots.
The graded category means the additive graded idempotent
completion of the homogeneous quotient before taking an
ungraded Karoubi envelope. In the notation of \cite[(10.4)]{BSW}
the local dot relation at the first strand is $x^{m_i}=0$,
with exponent zero killing that color on the vacuum.
The prescribed rightmost bubbles are monomials as series,
so the relations are homogeneous. The equivalence of
\cite[Theorem 10.8]{BSW} recovers the ungraded cyclotomic
Brauer category. Indeed every ungraded indecomposable summand of
a word occurs by decomposing the word homogeneously and using
Lemma~\ref{local} and Krull--Schmidt. Two homogeneous lifts of
the same indecomposable are shifts of one another: decompose
inverse ungraded maps into homogeneous parts and use locality
on the degree-zero part of their composite.

For a finite symmetric interval $S$ containing all roots take
the column of Lemma~\ref{restrict} at the prescribed source.
Every indecomposable in the image is obtained from an
indecomposable of this column. More precisely, the nonzero
images of column indecomposables stay indecomposable, and two
such images can be isomorphic only when the sources are
isomorphic. For the last statement lift mutually inverse maps
using fullness. Each degree-zero composite maps to the identity
and is a unit in its local endomorphism ring, because the kernel
is a proper ideal contained in the radical. Adjusting the lifts
gives an isomorphism. Existence follows by decomposing words
and using Krull--Schmidt.

\begin{lemma}\label{survive}
A normalized indecomposable with top label $b$ has nonzero
cyclotomic image if and only if $c_b^-\eta_\Lambda\ne0$.
\end{lemma}
\begin{proof}
Put $d=d(b)$. In the category of words of length $d$ quotient
by all maps factoring additively through shorter words, including
shifts. In the principal column the resulting algebra of words
of fixed root content is the quiver Hecke algebra with the
signed geometric parameters of \cite[(6.17) and Lemma 6.3]{BWW}, with the
following qualification: before specializing the rightmost
bubbles one retains their polynomial algebra. The stratum
projective with the bubbles specialized to the augmentation is
the top $c_b$ of the chosen summand. This description follows
directly by choosing reduced diagrams with every cap below
every cup. A diagram with fewer than $d$ propagating strands
factors through a shorter word. The surviving diagrams are
dotted permutation diagrams with rightmost bubbles.
The quotient of the cup--cap free relations is the quiver
Hecke presentation.

In the cyclotomic category the corresponding quotient is
exactly the ordinary cyclotomic quiver Hecke algebra of weight
$\Lambda$ on these contents. We justify equality here since a
surjection alone would not suffice. Killing shorter factorizations
in the Brauer category kills the contraction generators.
For the uncolored $d$-strand object the result is the degenerate
cyclotomic Hecke algebra: the remaining relations are its
presentation and its dimension is $a^d d!$, by the admissible
dotted matching basis \cite[Theorem C]{RS}. Here is a direct
check of the ideal. A contraction factors through $d-2$.
For the converse choose normally ordered bases with input caps
below output cups. Any diagram $d\to m$ for $m<d$ can be drawn
with a first cap $A$ on the free tensor side, preceded by an
endomorphism of $d$ carrying the input permutations and dots.
Dually a map back has a final cup $U$ followed by an
endomorphism. We may make these choices because sliding dots
past crossings has lower dot-degree correction terms, so this
ordering still spans by induction on dot degree. Each composite
is thus a sum of $X U b A Y$ with $b$ an endomorphism of $d-2$.
The two new strands are on the free side, so $UbA$ is the
extension of $b$ times the contraction $UA$. This proves
equality with the contraction ideal, with the cases $d=0,1$
immediate. The ordinary
cyclotomic quiver Hecke algebra surjects onto the quotient of
colored words by the diagram relations, as in the proof of
\cite[Lemma 10.6]{BSW}. Its total dimension is the same by
the Brundan--Kleshchev isomorphism \cite{BK}. Only finitely
many colors occur at bounded length. To restrict to $S$, let
$E_S$ be the word algebra in length $d$ on $S$ and $J_S$ the
ideal of factorizations through shorter words on $S$. Write
$E,J'$ for their unrestricted versions and $\epsilon$ for
the sum of length-$d$ word idempotents on $S$. We have
surjections
\[
 R^\Lambda_d(S)\longrightarrow E_S/J_S\longrightarrow
 \epsilon(E/J')\epsilon .
\]
The first uses reduced diagrams on $S$, the second allows all
intermediate colors. Their composite is the corner of the
isomorphism just proved, since through diagrams preserve root
content and $\epsilon R^\Lambda_d\epsilon=R^\Lambda_d(S)$.
Both arrows are therefore isomorphisms.

By ordinary highest weight categorification
\cite{KK,Web}, projection of the top quiver Hecke projective
has class $c_b^-\eta_\Lambda$. Here the projection on
Grothendieck groups is the usual highest vector map: it sends
each word projective to the corresponding product of negative
generators on the vacuum, and these products span over $\Q(q)$.
Thus a nonzero top forces a nonzero image.

Conversely, if the top vanishes while the image survives, the
image identity factors through a finite sum of shorter words.
Take the degree-zero part, inserting shifts in the intermediate
sum. Fullness lifts the factors to the principal column. Their
composite on the indecomposable is a unit by locality as above.
This would make the original summand a retract of shorter words,
contrary to its nonzero top. This proves both implications.
\end{proof}

\begin{proof}[Proof of Theorem \ref{main}]
In the integral case the source restricted to $I$ is
$\bar\Lambda$. In the half-integral case \cite[(10.3)]{BSW}
gives $\kappa=\bar\Lambda$ for even $a$ and
$\kappa=\bar\Lambda+\bar\varpi_h$ for odd $a$.
The extra weight in the integral case, if present, belongs to
a different connected component. For odd $a$ on the half-integral
line apply \cite[Lemma 3.2]{BWW} with shift $-\bar\varpi_h$.
This takes the source to $\bar\Lambda$ and the exponents to
\eqref{exponent}. It fixes words, commutes with bar and leaves
$\nu_i-\va_i$ unchanged. By \eqref{j} it therefore intertwines
the $\jj$ maps. The shift preserves the divided-power integral
form by \cite[Lemma 3.2]{BWW}. Lemma~\ref{integral} now
identifies the shifted $C_b$ with the canonical lift of $c_b$
in the new column. This proves the claimed normalization, without assuming
that changing one exponent in the unmodified embedding fixes
the representation.

By Theorem~\ref{univ} the column basis is now the modified
canonical basis for the indicated source. Stability sends it
to the module basis or zero. For precision about the zero
case, the based projection has distinct nonzero images and
spans the module. Whenever $c_b^-\eta_\Lambda\ne0$, the leading
term identifies the image as the $\ii$-canonical vector with
that label. Those labels already index the whole ordinary
canonical basis of $L(\Lambda)$ and hence the entire
$\ii$-canonical basis. Thus all other images vanish. By
Lemma~\ref{survive} the two projections have identical kernels
on split Grothendieck groups and identical surviving labels.
They intertwine the generator actions by construction. This
proves the desired isomorphism on each finite interval.

Any two words and any finite relation between their summands
lie in a common finite interval. The identifications agree
on nested intervals because both send words to the same
products on the vacuum and words span over $\Q(q)$. The groups
are free over $\A$, so they agree integrally. The ordinary
highest weight module is the union of the corresponding
highest weight submodules and their bases are compatible as
in Theorem~\ref{univ}. This proves the infinite-line assertion.

Finally each indecomposable projective has a unique simple
head up to the indicated shift. Explicitly the representable
of an indecomposable has as maximal subfunctor the radical of
maps into it, since any nonradical map onto it splits on a
summand. The residue endomorphism field is $\C$. Every simple
is a quotient of a shifted representable by Yoneda. Hence, with
$L_t$ the head normalized against $P_t$, the pairing
\[
  \sum_{m\in\Z} q^m
  \dim_\C\Hom_{\rm gr}(P_b,L_t\langle m\rangle)
       =\delta_{bt}
\]
identifies the simple classes with the stated dual functionals.
It is linear for the projective shift and antilinear for the
simple shift, or bilinear after conjugating the second lattice.
\end{proof}

\section{Scope of the comparison}
The argument uses type D tilting characters only after forgetting
the grading. It needs neither saturation of a finite tensor
support nor a graded equivalence with parabolic category
$\mathcal O$. In particular the repeated auxiliary root $N$
does not enter any assertion of pairwise spectral separation.
The general passage to positive characteristic would require
a replacement for the characteristic-zero identification of
the two ordinary bases and the tilting character argument.
The theorem does not identify a modular canonical basis.

\end{document}